\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Minimum hulls with $6h+5$ sides]{The minimum hull coefficient for animals\\ of regular $(6h+5)$-gons}
\newcommand{\area}{\operatorname{area}}
\begin{abstract}
For every sufficiently large $k\equiv5\pmod6$ the minimum
hull area per cell of a whole-side connected animal tends
to
\[
   \cos\left(\frac\pi6-\frac{\pi}{3k}\right)
                   \frac{1+\sec(\pi/k)}2
\]
at apothem one half. This holds also for paths with no
additional contacts. When incidental boundary contacts
are allowed the error has order the square root of the
number of cells. Attaining the exact row height requires
order $k$ whole-side steps. We show that nearly tight sectors
force neighbouring triangles into disjoint pairs. Their
areas can be bounded without a Taylor remainder by keeping
track of the orientation of the two cells at the ends
of a diagonal. This gives the last of three residue
formulas for the leading coefficient for large odd polygons.
For strict paths in all three classes a varying connection
length gives an error $O_k(n^{d/(2d-1)})$, $d=\varphi(k)/2$.
\end{abstract}
\maketitle

\section{Statement}
Let $H_k(n)$ be the smallest area of the convex hull of
$n$ regular $k$-gons of apothem one half with disjoint
interiors and connected graph of whole-side adjacencies.
Write $H_k^p(n)$ if the cells must form a path with
nonconsecutive cells disjoint even on their boundaries.
See \cite[II.10 and II.11(6)]{K} for the minimum
hull problem and the authors of the enumeration study \cite{KK} for the animals.
Put
\[
 k=6h+5,\quad t=\pi/k,\quad D=\sqrt3/2,\quad
 \alpha=\pi/6-t/3,
\]
\[
 c=\cos\alpha,\quad s=\sin\alpha,\quad g=(1+\sec t)/2 .
\]

\begin{theorem}\label{main}
For all sufficiently large $k$ in this residue class,
with $d=\varphi(k)/2$ and absolute $a>0,C$,
\[
 cgn+a\sqrt n-C\le H_k(n)\le H_k^p(n)
                 \le cgn+C_k n^{1/2+1/(2d)}.
\]
In addition $H_k(n)\le cgn+O(k\sqrt n)$, so the ordinary
excess has order $\sqrt n$ for fixed $k$.
For every fixed positive integer $m$, the upper bound
$cgn+O_m(\sqrt n+nt^m)$ holds uniformly in $n$ as
$k$ tends to infinity in this class.
\end{theorem}

The coefficient has expansion
\[
                      cg=D+t/6+7Dt^2/36+O(t^3).
\]
The first correction was found in \cite{F}. Together
with \cite{T,A} we now have the following limits of
$H_k(n)/n$ and $H_k^p(n)/n$ for each sufficiently large
odd $k$, as $n\to\infty$.
\[
\begin{array}{cl}
\toprule
 k\bmod6&\text{Limit}\\ \midrule
 1&\cos(t/2)Y\quad\text{with $Y$ from \cite[eq.~(1)]{A}}\\
 3&D\big(1+(1-\cos t)/\cos(\pi/3-t)\big)\\
 5&\cos(\pi/6-t/3)(1+\sec t)/2\\
\bottomrule
\end{array}
\]
Divide by $(k/4)\tan t$ for the corresponding limits in
cell units. The proof gives an asymptotic threshold.

\section{A local accounting of the first-order bound}
We refine the sector calculation of \cite{F}, doubling
its weights. The refinement will let us remove whole
triangles from the calculation. We use the cap lemma of
\cite{S} in the following form. For $n\ge2$ the centres
have unit separation and each has a unit neighbour. Put
$P$ equal to their hull, $R=1/\sqrt3$ and $B$ equal to
the unit disk. The Voronoi cell at $z$ cut by the disk
of radius $R$ has area $D+\delta_z$ with $\delta_z\ge0$.
Its part inside $P+\tfrac12B$ has area at least
$D+\min(\delta_z,c_0)$ for an absolute $c_0>0$ except
at $O(1)$ centres.

Call a centre good if $\delta_z\le1000t$, and write $b$
for the number of bad centres. For small $t$ a good centre
has six neighbours at distances $1+O(t)$ with successive
angles $\pi/3+O(t)$, including every unit neighbour.
Their bisectors delimit the full Voronoi cell inside
$P$, since they enclose the centre in a hexagon of
inradius at least $D-O(t)$, and the Voronoi radius
is $R+O(t)$. No seventh centre can be within $1.3$
by unit separation. Use the triangles from a centre
to successive neighbours. At good vertices of the same
triangle these descriptions agree, by the angles and
lengths. Give each edge $e$ between good neighbours
the weight
\[
                     w_e=2\sqrt3(|e|-1)/t .
\]
The weights are nonnegative and bounded. Allow two copies
of each weight, one for each side of the edge.

Choose a spanning tree of the side contacts. Use a
centre for the sector calculation if every centre within
distance two, including itself, is good. At most $25b$
centres are omitted by packing disks of radius $1/2$.
Between consecutive tree rays at such a centre take the
sector of $m$ near-equilateral triangles, using a complete
turn at a leaf. All sides are between good neighbours.
Write $I$ for the weight sum on internal rays, $W$ for
the sum on outer edges opposite the centre. Bounding
rays have zero weight. A triangle with radial weights
$u,v$ and outer weight $w$ has angle
\begin{equation}\label{angle}
        \pi/3+(2w-u-v)t/6+O(t^2)
\end{equation}
at the centre by the cosine law. Since the sector
angle is $2pt$ for some integer $p$, putting $j=p-m(h+1)$
gives
\begin{equation}\label{balance}
        W-I=m+6j+O(t),\qquad\sum_{\rm sectors}j=-1
\end{equation}
at each sector centre.

Give each sector the demand $2(1+j)$. This sums to
$2(d_z-1)$ at tree degree $d_z$. A sector is active
if $j\ge0$. It uses the copies opposite its centre in
its triangles, totalling $W$. Inactive sectors use no
copies and have nonpositive demand. We keep their
negated demands as slack.

\subsection*{Assigning the copies}
For $m\ge2$ an active sector has excess
\begin{equation}\label{budget}
         W-2(1+j)=m-2+I+4j+O(t).
\end{equation}
For $m=1$ we have $I=0$ so $j\ge0$, and if $j\ge1$
the excess is at least $3-O(t)$. Call $m=1,j=0$ a short
sector. It has an outer edge $AB$ of weight $1+O(t)$
and needs one more unit up to $O(t)$. The other copy
of $AB$ cannot correspond to another one-triangle
sector since the four tree edges would form a cycle.
In particular the short edges are distinct.

Use the following payment rule, as in \cite{F}.
\begin{enumerate}
\item If the other copy is unused, assign it to the short
sector.
\item If the copy is used in an active sector away from
the two end triangles, spend one unit from $m-2$ there.
\item If it is in an end triangle $ABF$ at $F$, say with
$AF$ a tree edge, spend the internal weight of $AB$ at
$A$. Indeed with $C$ the short centre, $AC,AF$ bound
a two-triangle sector containing the internal ray $AB$.
If $A$ is a sector centre, this is active since
$I=1+O(t)$ and otherwise \eqref{balance} would give
$W<0$. If $A$ is omitted we leave the short sector
unpaid, at a cost of at most two.
\end{enumerate}
The last exception occurs at most $150b$ times by the
degree bound on the good neighbours of omitted good
centres. No resource is spent twice. In particular
the third rule uses distinct internal rays of two-triangle
sectors. For this rule transfer the actual internal weight,
and for the second transfer exactly one.

Define the slack of each active sector as its received
weight less its demand, after transfers, counting an
unpaid short sector with its demand reduced by two.
Every slack is at least $-O(t)$. Each unused copy left
after this assignment is a separate nonnegative slack.
The sum of all slacks equals the sum of the two copies
of every weight less the total adjusted demand.

\section{Tight neighbourhoods}
Consider a sequence with $t\to0$ and disks of radii
tending to infinity around chosen centres. Suppose all
vertices there are sector centres and all sector slacks
and unused copies left over tend uniformly to zero.
As in \cite{A}, take a labelled limit on each fixed
patch. The centres form a triangular lattice in the
limit, since every point forces its six nearest neighbours
and distinct centres stay at least one apart. Propagation
from the origin gives the whole lattice, whose covering
radius excludes other points. We may pass diagonally to
fixed incidences of tree edges, types, sector integers
and payment decisions and to limiting weights. The
integers are bounded by \eqref{balance}. In this section
all weights and slacks refer to the limit.

\begin{lemma}\label{structure}
In the limit each vertex has one inactive sector with
$j=-1$ and at least four triangles. All its other sectors
have $j=0$ and one or two triangles. In a two-triangle
active sector the internal weight is zero and the two
outer weights sum to two.
\end{lemma}
\begin{proof}
Tightness of inactive sectors and \eqref{budget} first
force all $j$ to be $-1$ or zero. Indeed at most $m-2$
middle units and $I$ internal units can be spent in
\eqref{budget}. There is just one inactive sector by
\eqref{balance}. Every middle slot of a longer active
sector must be spent, and all its internal weights vanish
except possibly a weight of one in a two-triangle sector
used in the third payment rule.

That rule cannot occur. In its notation the sector at
$A$ would have outer weight three, one outer edge $BC$
being a tree edge. Thus $BF$ has weight three. But it is
an internal ray in the active sector at $F$, where every
internal weight is at most one. This proves that all active
internal weights vanish. Every active sector of length
at least two has middle outer edges of weight one and
its two end weights sum to two. In particular every
positive weight is at most two, since unused positive
copies must be assigned to short sectors.

The triangle on the other side of a short edge $AB$
has no tree edge. Indeed $AB$ is not a tree edge, and
if $AF$ were one then the two-triangle sector at $A$
would have internal weight one. It cannot be inactive
by \eqref{balance}, or active by the previous paragraph.
Nor can two short edges have the same opposite triangle.
At their common endpoint the two tree edges towards
the two short centres would bound three triangles with
two positive internal rays of weight one. The sector
cannot be active, and in an inactive three-triangle
sector $I-W=3$, which is impossible with $I=2$.

There cannot be two positive edges in any triangle.
At the common endpoint of two such edges, both rays
are internal to the inactive sector. At the other end
of each positive edge the triangle is also in an inactive
sector because the edge there is internal. Hence the
copy of each weight opposite its edge in this triangle
is unused by active sectors. Both edges would have to
be short edges with this same opposite triangle.

Finally every positive edge at a vertex is next to a
tree ray there. For a short edge this follows from its
definition. For another positive edge both copies are
used in active sectors, necessarily at end triangles.
Thus there is a tree edge on each side joining one
endpoint to the opposite vertex. If both were at the
same endpoint, the intervening two-triangle sector would
be inactive with $I\le2$ and $I-W=4$, impossible.
This proves the assertion at both ends.

An inactive sector cannot have one triangle. With two
triangles $I\le2$ and with three $I\le2$ as consecutive
rays cannot both be positive. These contradict
$I-W=6-m$. Hence the inactive sector has at least four
triangles, as claimed.
\end{proof}

\begin{figure}
\centering
\begin{tikzpicture}[scale=1.68]
\begin{scope}
\coordinate (C) at (0,.866);
\coordinate (A) at (-.5,0);
\coordinate (B) at (.5,0);
\coordinate (F) at (0,-.866);
\draw[very thick] (A)--(C)--(B);
\draw[blue!75!black,thick] (A)--(B);
\draw[dashed] (A)--(F)--(B);
\foreach \p/\d in {A/left,B/right,C/above,F/below}
 \fill (\p) circle(.025) node[\d] {$\p$};
\end{scope}
\begin{scope}[xshift=3.1cm]
\coordinate (Z) at (0,.5);
\coordinate (X) at (0,-.5);
\coordinate (B) at (-.866,0);
\coordinate (C) at (.866,0);
\coordinate (P) at (-.866,-1);
\draw[very thick] (B)--(Z)--(C) (X)--(P);
\draw[dashed] (P)--(B)--(X)--(C);
\draw[blue!75!black,thick] (Z)--(X);
\foreach \p/\d in {Z/above,X/below,B/left,C/right,P/below}
 \fill (\p) circle(.025) node[\d] {$\p$};
\end{scope}
\end{tikzpicture}
\caption{The two pairs in lattice coordinates. Heavy black
lines are tree edges. At right $BX$ has positive limiting
weight. The tree edge $XP$ fixes the orientation at $X$.}
\end{figure}

\section{Area of the forced pairs}
Return to the sequence of actual polygons giving the limit.
Call the two types the two possible orientations of a
cell. Their normal grids differ by $t$ modulo $2t$
because a shared side changes the cell to its negative.
Put $\lambda=2(h+1)t=\pi/3+t/3$ and $\nu=t/6$. By
\eqref{angle} each triangle angle differs from $\lambda$
by
\begin{equation}\label{phase}
                   -(2-2w+u+v)\nu+o(t)
\end{equation}
in terms of the limiting weights. Thus, measuring turns
from a tree ray, we can read the ray positions modulo
$2t=12\nu$. Opposite rays differ by $6\nu$ modulo $12\nu$.

\begin{lemma}\label{short}
The triangle of a short sector together with the opposite
triangle on its outer edge has area at least $cg$ for
all sufficiently late members of the sequence.
\end{lemma}
\begin{proof}
Use $C,A,B,F$ as in the figure. We have $|CA|=|CB|=1$
and the included angle is exactly $\lambda$, so
$|AB|=2a_0$ and the altitude of $C$ is $b_0$, where
$a_0=\sin(\lambda/2)$ and $b_0=\cos(\lambda/2)$. The other two sides
$AF,BF$ have length $1+o(t)$ since $AB$ has positive
weight. Consequently $F=A+B-C+o(t)$ by the two circle
equations, whose gradients at the limiting intersection
are independent.

We claim that $F$ has the type of $C$. At $F$ the two
rays towards $A,B$ are not tree rays. Their triangle
belongs to the inactive sector since there are no middle
triangles in active sectors. In an inactive sector each
positive outer weight is one, coming from a short edge
on the other side. Thus every loss $2-2w+u+v$ in
\eqref{phase} is nonnegative. The first and last losses
are at least two because a short edge cannot have a tree
edge in its opposite triangle. The losses sum to twelve
by \eqref{balance}. Hence every internal ray at $F$
misses its own normal grid by at least $2\nu+o(t)$.
But $FA$ agrees in direction with $BC$ up to $o(t)$,
which lies on the grid of $B$. Thus $F$ has the opposite
type from $B$, proving the claim.

The directions from $F$ to $A,B$ are within $o(t)$ of
the negatives of normals at $F$. For opposite types
the difference body is twice the starting cell. Both
distances are therefore at least
$\sec(t-o(t))=1+t^2/2-o(t^2)$. If $z$ is the altitude
of $F$ over $AB$, the smaller horizontal distance to
an endpoint is at most $a_0$. Hence
$z^2\ge b_0^2+t^2-o(t^2)$ and
$z\ge b_0+t^2/(2D)-o(t^2)$.
The area of the pair is at least
\[
        2a_0b_0+t^2/(4D)-o(t^2)
            = c g + (D/12)t^2+o(t^2).
\]
Indeed $2a_0b_0=\sin\lambda=D+t/6-Dt^2/18+O(t^3)$.
The strict quadratic margin proves the lemma.
\end{proof}

\begin{lemma}\label{two}
The two triangles of a two-triangle active sector have
area at least $cg$ for all sufficiently late members.
Neither triangle is in another such sector.
\end{lemma}
\begin{proof}
Write $Z$ for the centre, $ZB,ZC$ for the tree edges,
and $ZX$ for the internal ray. Suppose the outer edge
$BX$ has positive limiting weight $p$ by choosing the
sense of reading, so $0<p\le2$. It cannot be a short
edge since its triangle here has a tree edge. By the
proof of Lemma~\ref{structure}, in the triangle across
$BX$ the edge $XP$ is a tree edge and $BP$ has weight
zero. Also $ZX$ has weight zero and neither $BX$ nor
$CX$ is a tree edge: together with $ZB$ or $ZC$ this
would force a one-triangle sector with outer edge $ZX$
of positive weight.

Take the counterclockwise order $ZB,ZX,ZC$, reflecting
if necessary. Relative to the grid at $Z$, the direction
$ZX$ has offset $(2p-2)\nu+o(t)$ by \eqref{phase}.
At $X$ the order is $XZ,XB,XP$. The outer edges in
these two triangles have zero weight and the radial
weights are $0,p,0$. Thus $XZ$ has offset
$(4+2p)\nu+o(t)$ from the grid at $X$. Reversing the
first direction adds $6\nu$ modulo $12\nu$, so the
two grids agree, since the alternative differs by $6\nu$.
In particular $X$ and $Z$ have like types.

The bisector of the sector at $Z$ is an exact side
normal, since the sector angle is $2\lambda$.
The internal ray makes angle at most $t/3+o(t)$ with it.
For like types the difference body is a regular $2k$-gon
of apothem $g$ with this facet normal. Since the angle is
less than $t/2$, the projection of $ZX$ on the bisector
is at least $g$. The sum of the two triangle areas is
this projection times $\sin\lambda=c$, proving the bound.

In triangle $ZBX$ the only tree edge is $ZB$. If $B$
also uses this triangle in an active two-triangle sector,
the same argument gives $B$ and $X$ like types. But
$Z$ and $B$ have opposite types. The other triangle
is handled identically, irrespective of the weight of
$CX$.
\end{proof}

\section{Using the exact bounds at most centres}
We spell out the uniformity and the effect on the earlier
accounting. There are absolute constants $L,\eta>0$ and
a threshold in $k$ such that the following statements
hold at a centre with all vertices within $L$ sector
centres and all slacks there below $\eta$. Include the
remaining unused copies in this condition, located at
their edge midpoints. Every active sector there has
$j=0$ and is short or has two triangles. For each of
these sectors remove the pair of triangles in
Lemma~\ref{short} or \ref{two}, including all six edge
copies on their sides, one for each incidence of a side
and a triangle. The pairs are disjoint as sets of triangles,
have area at least $cg$, and all removed copies are
accounted for solely by the indicated sector or as
remaining unused copies.

Indeed failure for increasing radii and thresholds in
$k$ and decreasing $\eta$ would produce the labelled
limit above. For a short sector the opposite triangle
has no tree edges and is opposite no other short sector.
The two copies of its base pay that sector. At $A,B$
the opposite triangle is in an inactive sector because
the base is an internal ray of positive weight. For a
two-triangle active sector both triangles have exactly
one tree edge, and the only possible second active use
is excluded by Lemma~\ref{two}. The internal edge is
not the base of any short sector, since the two triangles
on it each have just one tree edge. Thus the other copies
in the removed pairs are unused or have weight zero on
a tree edge. More explicitly a tree edge cannot be the
base of a short sector, and in the opposite triangle
of a short sector no other side is such a base. No
transfer involving these sectors is needed. These
incidence statements hold on a fixed neighbourhood of
the limit and hence along the sequence, a contradiction.
We may make $L$ larger and $\eta$ smaller so that each
removed sector slack and each removed unused copy is
less than any fixed positive tolerance used to identify
strict defects below.

For precision in counting, first fix a radius and tolerance
giving the stated local conclusions. Let $q$ count all
slacks at least that tolerance, with unused copies included.
Remove pairs only at centres for which the full local
condition holds, increasing the inspection radius by
three to ensure the removed copies lie in the inspected
region. No slack counted by $q$ is removed. By unit
separation all but $O(b+q)$ centres qualify. If $p$ pairs
are removed, the number of active sectors at each qualifying
centre is its degree minus one. Hence
\[
              n-2-O(b+q)\le p\le n-2 .
\]
Ignoring the inactive sector of demand and slack zero
at each qualifying centre, there
are only $O(1+b+q)$ sectors requiring any further estimate,
and at most $6n-6p$ copies left. The latter count follows
from the six neighbours at each good centre.

Let $W'$ be the sum of remaining copies. The total
initial demand is at least $2(n-2)-250b$ before paying
for the exceptional omissions, since $d_z\le6$.
The unpaid shorts reduce this by at most $300b$.
Each removed active sector has demand two. Summing the
remaining slacks therefore gives
\begin{equation}\label{remainder}
 W'\ge 2(n-p)-4-550b+\eta q-O(t)(1+b+q).
\end{equation}
Here $\eta$ denotes the fixed tolerance defining $q$.
No $O(t)$ error per removed pair has been introduced.

To convert \eqref{remainder} into area, divide each full
Voronoi cell of a good centre into portions in its six
incident triangles. As in \cite{T}, subtract
$(\gamma-\pi/3)/6$ from a portion with angle $\gamma$.
The adjustments sum to zero at each centre and in each
removed triangle. For incident side lengths $a,b_1$
and opposite angles $A,B_1$ the original portion is
$(a^2\cot A+b_1^2\cot B_1)/8$. Taylor expansion gives
the adjusted value
\[
              D/6+t(w_1+w_2)/24+O(t^2).
\]
Here use the same distance formula for weights to bad
neighbours, discarding them after expansion. Each
remaining edge copy on a good pair contributes at both
endpoints. Indeed on either side of the edge the two
good vertices have the same third neighbour, even if
bad, by unit separation and the near-equilateral angles.
There are $6(n-b-p)$ portions left. Adding the parts
at bad centres inside $P+\tfrac12B$ therefore gives hull
area at least
\[
  pcg+(n-p)D+tW'/12+1000tb-O(1)-O(t^2)(1+b+q).
\]
Since $cg=D+t/6+O(t^2)$ and $n-p=O(1+b+q)$, this is
at least $ncg-O(1)$ by \eqref{remainder}, absorbing
the quadratic errors with the positive multiples of
$tb$ and $tq$.

For completeness, if $b'$ bad disks of radius $R$ extend
outside $P$, their deficits are bounded below by an
absolute positive constant since six neighbours of a
near-regular hexagon enclose that disk. Thus there is
an additional gain of order $b'$ up to a bounded loss.
Also at least $\max(0,\operatorname{per}(P)/2-\pi R^2b')$
of the exterior strip is uncounted because good cells
in the Voronoi sum are contained in $P$. Together these
give the boundary term since $\operatorname{per}(P)
\ge\sqrt n-1$ by packing the inscribed disks in a disk
of radius $\operatorname{per}(P)/2+1/2$. This proves
the lower bound.

\section{Paths approaching the bound}
Use outward normals at angles $-\alpha+2t\mathbb Z$
on type $A$ and the opposite normals on type $B$.
The downward vertical belongs to the first grid since
$\pi/2-\alpha=2(h+1)t$. At a right endpoint $P$ place
the following row of centres, $0\le i\le L$,
\[
 A_i=P+(-2ic,0),\qquad B_i=P+(-(2i+1)c,-s).
\]
The steps to the right from $A$ and $B$ are at angles
$-\alpha$ and $\alpha$ respectively. They are legal
since $2\alpha=(2h+1)t$. Translate this row through the
first $J$ nonnegative multiples of
\[
                       (2Mc+x,y),
\]
where $M$ is a large fixed integer, $y>g$ and
$|x|+|y-g|=o(t)$.

The like-type exclusion body is a regular $2k$-gon
of apothem $g$, with a horizontal facet at height $g$.
Thus like types in distinct rows miss strictly. For
unlike types in neighbouring rows the closest possible
squared distance is at least
\[
 (c-|x|)^2+(y-s)^2=1+2Dt/3+o(t)>\sec^2 t.
\]
All other nonconsecutive distances have a fixed margin
above one. This test allows each row one further step
to the right. We shall use the extra cell to start a
connection.

\subsection*{The allowable translations}
We recall the path approximation lemma of \cite{A}.
From two starts of type $A$ one can descend along two
legs of equal length ending at type $A$ so that the
first displacement minus the second approximates any
vector of length at most two to within $O_k(Q^{1-d})$
in $O_k(Q)$ steps for $Q\ge2$. Alternatively the error
is $O_m(t^{m+2})$ in $O_m(1)$ steps. The width is
bounded absolutely. To see why the change of grids
does not affect the lemma, put $\omega=e^{2it}$ and
$v=e^{-i\alpha}$. The four-step blocks now start with
a vertical and alternate verticals with the two tilts
$\pm t$. At a single position one can still realize
either sign of $v\omega^j(1-\omega)$, using the type
whose two choices have midpoint direction in the
downward semicircle. Hence the generators of the
difference module and the horizontal corrections in
that proof work unchanged. Modified steps are within
$\pi/2+2t$ of downward and separated from one another
and the ends by at least eight ordinary steps.

Target $(0,g+C'_k Q^{1-d})$ with $C'_k$ larger than
twice the error constant. Take the actual displacement
difference as $(x,y)$. For fixed sufficiently large
$k$ all strict distance tests above hold once $Q$ is
large, by continuity of the unlike-type test at $(0,g)$.
In the uniform version target $(0,g+10t^{m+1})$ instead.

\subsection*{Exact height with incidental contacts}
There is a shorter construction for the ordinary minimum.
Only the vertical component is critical. Put
\[
 \omega=e^{2\mathrm i t},\quad u=\omega^{(k-1)/2}
       =-e^{-\mathrm i t},\quad U=u+u^{-1},\quad
 r_0=(u-1)/U.
\]
Then $U=-2\cos t$ and
\[
              2\Re r_0=1-2/U=2g,\qquad
              \Im r_0=-\tfrac12\tan t.
\]
We can cancel the first-order imaginary part without
changing the real part. Choose $j$ with $2jt$ nearest
to $\arccos(1/8)$ and set
\[
 r=r_0+(\omega^{j+1}-\omega^j)
              -(\omega^{-j-1}-\omega^{-j}).
\]
The added imaginary part is
$4\sin t\cos((2j+1)t)=t/2+O(t^2)$.
Thus $\mathrm i r=x+\mathrm i g$ with $x=O(t^2)$.
Since $u^2$ has odd order $k$, $U^{-1}$ is $-u$
times the sum of the odd powers of $u^2$ up to
exponent $k-2$. Consequently $r$ is a sum of $O(k)$
differences of powers of $\omega$. As $-\mathrm i$
is a normal at $A$, the displacement $\mathrm i r$
can be realized in $O(k)$ steps by the two-block
splitting argument after the exact translation lemma
in \cite{A}. The width remains bounded absolutely.

With $y=g$ the like-type exclusion test permits a
boundary contact. The unlike-type test still has
strict margin of order $t$. No change is needed in
the other separation estimates.

\begin{corollary}
The minimum number of whole-side steps to connect
two type $A$ centres at exact vertical separation $g$
in the above orientation, with unrestricted horizontal
separation, has order $k$.
\end{corollary}
\begin{proof}
The construction just given, completed by the bottom
row below, gives the upper bound. Divide the walk
displacement by $\mathrm i$ and call the result $d_0$.
Each summand is a signed power of $\omega$, and
$d_0+\bar d_0=2g=1-2/U$. Apply the cyclotomic
automorphism taking $\omega$ to $\omega^{(k-1)/2}$.
It commutes with conjugation and takes $U$ to a
real number of modulus $2\sin(t/2)$, since the image
of $u$ is $(-1)^{(k-1)/2}\exp(-\mathrm i(\pi/2-t/2))$.
Each transformed step still has modulus one. The
walk therefore needs at least
$(1/\sin(t/2)-1)/2$ steps.
\end{proof}

\subsection*{Connections and area}
At alternate pairs of right endpoints take the extra
step and then 39 downward steps with alternating choices
at ties. This brings both legs to type $A$. Append the
first approximating leg to the lower row and the second
to the upper. Their bottoms differ by $(2Mc,0)$, so
$M$ pairs of steps at $-\alpha,\alpha$ connect them.
Use a half-turn about the midpoint of the first right
and last left endpoints for connections on the other
side, choosing the pairs still to be joined. This
half-turn preserves the rows and interchanges types.

Here are the separation details. The first downward
step puts the centre at distance tending to $\sqrt3$
from the original endpoint and still farther from
earlier cells of that row. The rows above clear it by
height, the rows below by the horizontal increment.
Choose $M$ larger than ten times the width bound plus
ten. Then legs are separated horizontally, as are the
connecting bottom rows on the same side. Two successive
steps within a leg have resultant length at least
$\sqrt{2-2\sin(3t)}$, and any three descend at least
$2\cos t-\sin(2t)$. Longer runs retain a strict margin
since a possible upward step is isolated by ordinary
steps. Across each bottom turn the two-step distance
tends to $\sqrt3$. From the second step along the
bottom row the horizontal separation from the preceding
leg point is at least $2c-O(t)$. All points at least
two steps back up the leg clear the bottom row by height,
using the ordinary final blocks.

Take $J=\lceil\sqrt n\rceil$, $L=\lceil n/(2J)\rceil$.
With leg lengths bounded by $F=o(\sqrt n)$ the two
opposite families of connections are disjoint since
the parallel lines of endpoints have separation of
order $\sqrt n$. Truncate at $n$ cells. The enclosing
parallelogram for the row baselines has base $2Lc$,
height $(J-1)y$ and perimeter $O(\sqrt n)$. Its
$O(1+F)$ neighbourhood contains the cells and has area
at most
\[
                 ncy+O((1+F)\sqrt n).
\]
For fixed $k$ set $Q=\lceil n^{1/(2d)}\rceil$ and
$F=O_k(Q)$. In the uniform estimate $F=O_m(1)$.
A single row covers bounded sizes on increasing the
constants. With the exact height we have $F=O(k)$.
For $n\ge C_0 k^2$ with a sufficiently large absolute
$C_0$ this is at most a sufficiently small constant
times $\sqrt n$ for the same separation and area
estimates. Below this threshold one row costs
$O(n)=O(k\sqrt n)$. This completes the proof of Theorem~\ref{main}.

\section{A sharper bound for strict paths in all three classes}
In this section let $k$ be any sufficiently large odd
integer. Keep $t,D,d$ as before and write $A_k$ for
the limit in the table in Section~1. For fixed $k$
we can improve the exponent in the strict construction
by using a different precision at each connection.
The difficulty with a long thin array is that a single
long leg below the first row could enlarge the area by
the length of the leg times the length of a row.

\begin{theorem}\label{strict}
For all sufficiently large odd $k$,
\[
                 H_k^p(n)\le A_k n+O_k(n^{d/(2d-1)}).
\]
\end{theorem}
\begin{proof}
Use the rows in \cite{A}, \cite{T} and Section~6
respectively. Let $2a$ be the horizontal period, $Y$
the critical height, and $X_0$ the horizontal displacement
between corresponding right endpoints modulo the period.
Write $(X_1,Y_1)$ for the solution of the stagger
equations in \cite{A}. Then $A_k=aY$ with
\[
\begin{array}{c|ccc}
 k\bmod6 & a& Y& X_0\\ \hline
 1& \cos(t/2)&Y_1&X_1-\cos(t/2)\\
 3& D&1+(1-\cos t)/\cos(\pi/3-t)&0\\
 5& \cos(\pi/6-t/3)&g&0.
\end{array}
\]
For any sufficiently large integer $q$ we can achieve
an increment $(2Ma+x,y)$ between successive rows with
\[
 |x-X_0|+|y-Y|\le C q^{1-d},\qquad y>Y ,
\]
strict separation and connecting legs of length at
most $C q$, with bounded horizontal deviations. Here
and below constants can depend on $k$. Indeed apply
the approximation lemma of \cite{A} targeting
$(X_0,Y+C' q^{1-d})$ with $C'$ more than ten times
the error constant. In class three the vertical is a
normal on one grid and the generators and isolated
changes are exactly as in Section~6. The row test in
\cite{T} requires $y-Y>3|x|$, which holds. For that
class the slight upward tilt of isolated steps is
harmless by the two- and three-step estimates of
Section~6. The other two tests were given above and
in \cite{A}. Take $M$ fixed large enough for the
width bounds.

Put $u=n^{1/(2d-1)}$, $J=\lceil u^{d-1}\rceil$,
$L=\lceil n/(2J)\rceil$. Use $J$ rows of $2L+2$
cells, with gaps indexed $i=0,\ldots,J-2$ from the
bottom. For gap $i$ take
\[
 q_i=q_0^*+\lfloor\epsilon\min(i,J-2-i,u)\rfloor
\]
with $q_0^*$ a fixed admissible starting precision
and $0<\epsilon<Y/(4C)$. The increments differ in
total absolute error from the critical increments by
\[
 O_k\left(\sum_{l=1}^\infty l^{1-d}+Ju^{1-d}\right)
                         =O_k(1)
\]
since $d>2$. Hence the endpoints stay within bounded
distance of the two reference lines. Each connection
is made locally as before, taking the half-turn at
alternate gaps about the midpoint between a right
endpoint and the opposite left endpoint of the other
row in that pair. Only neighbouring rows enter the
row test. The uniform horizontal increment separates
different connections on the same side, and opposite
connections stay apart since $L$ has order $u^d$
and legs have length $O_k(u)$.

The downward excursions at gap $i$ are at most
$Cq_0^*+iY/4+O_k(1)$, while the lower endpoint is
at height at least $iY$. The reflected excursions
have the analogous bound from the top. Consequently
the full range of heights is $JY+O_k(1)$. In the
sheared coordinate $x' = x-(2Ma+X_0)y/Y$ the range
is at most $2La+O_k(u)$, including all cells.
Truncation gives the area bound
\[
 (2La+O_k(u))(JY+O_k(1))
             = nA_k+O_k(L+uJ)=nA_k+O_k(u^d).
\]
Increasing the constant covers bounded sizes.
\end{proof}

\begin{corollary}
Fix $B>0$. Consider complete arrays of $J\ge2$ of
these rows with $2L+2$ cells each, $L\ge1$, successive
height gaps $y_i>Y$, and at most $Bp$ additional cells,
where $p$ is the perimeter of the centre hull.
Assume that corresponding endpoints (left or right,
chosen separately at each gap) are connected by walks
of lengths $\ell_i$ with $\sum_i\ell_i\le Bp$.
Then the area is at least
$A_k n+c_{k,B}n^{d/(2d-1)}-C_{k,B}$ with $c_{k,B}>0$.
\end{corollary}
\begin{proof}
The vertical is a normal on one of the two grids, so
twice the vertical component of each step is an algebraic
integer in the real cyclotomic field of degree $d$, with
all conjugates bounded by two in magnitude. The exact
connection constructions here and in \cite{A,T} show
that $2Y$ is also such an integer, with conjugates
bounded in terms of $k$. Thus the nonzero norm of
$2(y_i-Y)$ gives $y_i-Y\gg_k \ell_i^{1-d}$. Summing
by convexity gives $\sum_i(y_i-Y)\gg_{k,B} J^d p^{1-d}$.

Let $T$ be the area minus $nA_k$ plus a sufficiently
large constant. The perimeter terms in the lower bounds
here and in \cite{A,T} give $p=O_k(T)$. By the diameter
bound $L,J=O_k(p)$, so $n=2LJ+O_{k,B}(p)$.
The extreme row baselines span area $2La\sum_i y_i$.
Subtraction yields $LJ^d=O_{k,B}(T^d)$, hence
$(LJ)^d=O_{k,B}(T^{2d-1})$. This proves the assertion.
\end{proof}

Before truncation the construction satisfies these
hypotheses since the total connection length is
$O_k(uJ)=O_k(L)$. This gives sharpness within this
class only. The general strict path problem does not
prescribe a decomposition into rows.

\section{Verification scope}
The file \texttt{Item21FiveExact.lean} checks the
scalar constraints on tight sectors, phase arithmetic,
the short-pair estimates and the accounting inequalities.
The file \texttt{Item21ExactRows.lean} checks the
trace inversion, ideal membership of the initial shift
and the doubled real part identity from the stated
root relations. The file \texttt{Item21RowScale.lean}
checks the area and taper estimates and the exponent
calculation for the row obstruction. The limiting configurations, geometric exclusions,
area decomposition and path construction are written
arguments.

\end{document}